\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Acyclic and star colorings of a graph and of its bipartite double cover}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\ca}{\chi_{\mathrm a}}
\newcommand{\cs}{\chi_{\mathrm s}}

\title[Colorings of bipartite double covers]{Acyclic and star colorings of a graph and of its bipartite double cover}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A proper coloring of the vertices of a graph is acyclic if no cycle has only two colors, and the acyclic chromatic number
$\chi_a(G)$ is the least number of colors in such a coloring. The direct product $G\times K_2$ is the bipartite double cover of
$G$. \v{S}pacapan and Tepeh Horvat proved in 2008 that $\chi_a(G\times K_2)\le\chi_a(G)$ and that $\chi_a(G)\le2n^2-n$ for
$n=\chi_a(G\times K_2)$, and they asked whether $\chi_a(G\times K_2)\ge c\,\chi_a(G)$ holds for some constant $c>0$. We show that
the answer is no. There are graphs $G$ for which $n=\chi_a(G\times K_2)$ is arbitrarily large and $\chi_a(G)$ is at least
$n^{6/5}/(16(\ln n)^{1/5})$. The same graphs show the same for the star chromatic number, where no path with four vertices may
have only two colors. The proof is short, and all constants are explicit. The vertices are the points of many affine planes,
and any two planes are joined along a random matching of parallel lines. We also give the smallest graph with
$\chi_a(G\times K_2)<\chi_a(G)$. It has six vertices.
\end{abstract}

\maketitle

\section{Introduction}

All graphs in this paper are finite and simple. A proper coloring of the vertices of a graph is called \emph{acyclic} if no cycle
has only two colors. It is called a \emph{star coloring} if no path with four vertices has only two colors. In other words, the
union of any two color classes induces a forest in the first case, and a forest whose components are stars in the second case. The
least numbers of colors are the \emph{acyclic chromatic number} $\ca(G)$ and the \emph{star chromatic number} $\cs(G)$. A cycle with
two colors contains a path with four vertices, so $\ca(G)\le\cs(G)$. Acyclic colorings go back to Gr\"unbaum \cite{G}, and for star
colorings we refer to \cite{A}.

The \emph{direct product} $G\times K_2$ has two vertices $(v,1)$ and $(v,2)$ for every vertex $v$ of $G$, and $(u,1)$ is adjacent to
$(v,2)$ if $u$ is adjacent to $v$ in $G$. There are no other edges. This graph is also called the bipartite double cover of $G$. If
$f$ is an acyclic coloring of $G$, then $(v,i)\mapsto f(v)$ is an acyclic coloring of $G\times K_2$. So
$\ca(G\times K_2)\le\ca(G)$, as \v{S}pacapan and Tepeh Horvat \cite[Lemma 2.6]{ST} observed. They also proved that
\begin{equation}\label{eq:square}
  \ca(G)\le2n^2-n\qquad\text{for }n=\ca(G\times K_2)
\end{equation}
\cite[Theorem 2.7]{ST}, gave a graph with $18$ vertices, $\ca(G)=4$ and $\ca(G\times K_2)=3$, and asked the following
\cite[Question 2.9]{ST}: \emph{Is $\ca(G\times K_2)\ge c\,\ca(G)$ for some constant $c>0$?}

The answer is no.

\begin{theorem}\label{thm:main}
For every prime number $q$ and every $N\ge2$ there is a graph $G$ with $q^2N$ vertices such that
\[
  \cs(G\times K_2)\le2qN\qquad\text{and}\qquad\ca(G)\ge q^2N-17q^6\ln(q^2N).
\]
\end{theorem}

For fixed $q$ and large $N$ the graph $G$ needs almost as many colors as it has vertices, and $G\times K_2$ needs only about $2/q$
times as many. Since $\ca\le\cs$, this is true for acyclic colorings and for star colorings. If $N$ is chosen of the order
$q^4\ln q$, we get a power of the number of colors.

\begin{corollary}\label{cor:power}
There are graphs $G$ for which $n=\ca(G\times K_2)$ is arbitrarily large and
\[
  \ca(G)\ge\frac{n^{6/5}}{16\,(\ln n)^{1/5}} .
\]
The same is true with $\cs$ instead of $\ca$ in both places.
\end{corollary}

So the exponent $2$ in \eqref{eq:square} cannot be replaced by a number below $6/5$. In Section~\ref{sec:star} we show that
\eqref{eq:square} is also true for the star chromatic number.

The idea is this. The vertices of $G$ are points $(i,x,y)$ with the coordinates $x$ and $y$ in a plane with the number $i$. The color of
$((i,x,y),1)$ depends only on $i$ and $x$, and the color of $((i,x,y),2)$ only on $i$ and $y$. The edges of $G$ are such that a set
with constant $x$ in one plane and a set with constant $y$ in another plane never span a path with four vertices. In $G$ itself, on the
other hand, there are so many cycles of length four that only few pairs of points can have a common color.

\section{Small examples}

Let $G$ be the graph with the vertices $a,b,c,x,y,z$, in which $bc$ and $yz$ and all nine pairs of a vertex in $\{a,b,c\}$ and a
vertex in $\{x,y,z\}$ are edges, see Figure~\ref{fig:six}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9,v/.style={circle,draw,inner sep=2pt,font=\small}]
  \node[v] (a) at (0,2.6) {$a$};
  \node[v] (b) at (0,1.3) {$b$};
  \node[v] (c) at (0,0) {$c$};
  \node[v] (x) at (3.4,2.6) {$x$};
  \node[v] (y) at (3.4,1.3) {$y$};
  \node[v] (z) at (3.4,0) {$z$};
  \draw (a)--(x) (a)--(y) (a)--(z);
  \draw (b)--(x) (b)--(y) (b)--(z);
  \draw (c)--(x) (c)--(y) (c)--(z);
  \draw[very thick] (b)--(c) (y)--(z);
  \node[left] at (-0.35,2.6) {$1\,1$};
  \node[left] at (-0.35,1.3) {$1\,2$};
  \node[left] at (-0.35,0) {$1\,3$};
  \node[right] at (3.75,2.6) {$4\,4$};
  \node[right] at (3.75,1.3) {$4\,2$};
  \node[right] at (3.75,0) {$4\,3$};
\end{tikzpicture}
\caption{The smallest graph with $\ca(G\times K_2)<\ca(G)$. The two numbers at a vertex $v$ are the colors of $(v,1)$ and $(v,2)$ in
an acyclic coloring of $G\times K_2$ with $4$ colors. The graph $G$ itself needs $5$ colors.}
\label{fig:six}
\end{figure}

\begin{proposition}\label{prop:six}
This graph has $\ca(G)=5$ and $\ca(G\times K_2)\le4$.
\end{proposition}

\begin{proof}
In an acyclic coloring of $G$ it is impossible that two of the vertices $a,b,c$ have the same color and two of the vertices $x,y,z$
have the same color, because these four vertices form a cycle. So one of the two triples has three colors, and the other triple needs
at least two other colors, since it contains an edge. If $a$ and $b$ have the same color and the other vertices have different new
colors, the coloring is acyclic. Hence $\ca(G)=5$.

The coloring of $G\times K_2$ in Figure~\ref{fig:six} has the color classes
\[
  F_1=\{a_1,b_1,c_1,a_2\},\quad F_4=\{x_1,y_1,z_1,x_2\},\quad F_2=\{b_2,y_2\},\quad F_3=\{c_2,z_2\},
\]
where $v_i$ stands for $(v,i)$. The edges between two classes are as follows.
\begin{center}
\begin{tabular}{ll}
$F_1,F_4$: $a_1x_2$, $b_1x_2$, $c_1x_2$, $a_2x_1$, $a_2y_1$, $a_2z_1$&\quad$F_1,F_2$: $a_1y_2$, $b_1y_2$, $c_1y_2$, $c_1b_2$\\
$F_1,F_3$: $a_1z_2$, $b_1z_2$, $c_1z_2$, $b_1c_2$&\quad$F_4,F_2$: $x_1b_2$, $y_1b_2$, $z_1b_2$, $z_1y_2$\\
$F_4,F_3$: $x_1c_2$, $y_1c_2$, $z_1c_2$, $y_1z_2$&\quad$F_2,F_3$: none
\end{tabular}
\end{center}
Each of these graphs is a forest, and no class contains an edge.
\end{proof}

A computer search shows that no graph with fewer vertices has $\ca(G\times K_2)<\ca(G)$ and that this is the only one with six
vertices. It also shows that $\ca(G\times K_2)=4$. For star colorings the smallest example is the cycle $C_5$. It has $\cs(C_5)=4$, and
$C_5\times K_2=C_{10}$ has the star coloring $1,2,3,1,2,3,1,2,1,3$ along the cycle.

\section{The construction}

Let $q$ be a prime number and $\mathbb F$ the field with $q$ elements. The elements of $\mathbb F^2$ are called points. The $q^2+q$
lines in $\mathbb F^2$ fall into $q+1$ \emph{directions}: the $q$ lines $x=\gamma$ have one direction, and for each $\mu\in\mathbb F$
the $q$ lines $y=\mu x+\gamma$ have one direction. We use three simple facts. The $q$ lines of one direction form a partition of the
points into sets with $q$ elements. Two lines of different directions have exactly one common point. Through any two points there is
exactly one line.

Let $N\ge2$. The vertices of $G$ are the elements $(i,x,y)$ of $\{1,\dots,N\}\times\mathbb F^2$. Those with the first entry $i$ form
the \emph{plane} $i$, which is a copy of $\mathbb F^2$. For all $1\le h<i\le N$ we choose a direction $d_{hi}$ and a bijection $\pi_{hi}$
from the lines with this direction in the plane $h$ to the lines with this direction in the plane $i$. We say that each line is
\emph{matched} with its image, and join every point of a line in the plane $h$ to every point of the line in the plane $i$ with which it
is matched. There are no edges inside a plane. So between any two planes there are $q$ disjoint copies of the complete bipartite graph
$K_{q,q}$.

\begin{lemma}\label{lem:upper}
$\cs(G\times K_2)\le2qN$ for every choice of the directions $d_{hi}$ and the bijections $\pi_{hi}$.
\end{lemma}

\begin{proof}
The vertex $((i,x,y),1)$ gets the color $(i,x,1)$ and the vertex $((i,x,y),2)$ gets the color $(i,y,2)$. These are at most $2qN$
colors. Edges of $G\times K_2$ connect vertices with different last entries and in different planes. So there are no edges inside the
color classes, and between two different classes there can only be edges if they belong to the colors $(i,x,1)$ and $(h,y,2)$ with
$i\ne h$.

The points of the first class are a line $R$ in the plane $i$ on which the first coordinate is constant, and those of the second class
are a line $S$ in the plane $h$ on which the second coordinate is constant. Let $d$ be the direction that was chosen for the planes $h$
and $i$. The directions of $R$ and $S$ are different, so at least one of them is not $d$. Suppose that the direction of $R$ is not $d$.
A point of $S$ is only adjacent to the points on one line of direction $d$ in the plane $i$, and this line has exactly one point in
common with $R$. So every vertex of the second class has at most one neighbor in the first class. If the direction of $S$ is not $d$,
then every vertex of the first class has at most one neighbor in the second class, by the same argument. In both cases the components
of the graph between the two classes are stars.
\end{proof}

\section{The lower bound}

Now we choose all $d_{hi}$ and $\pi_{hi}$ independently and uniformly at random. Then the following is true.
\begin{enumerate}
\item[(a)] Two given points in different planes are adjacent with probability $1/q$, because for every direction $d_{hi}$ the lines
through them are matched with probability $1/q$.
\item[(b)] Two given lines with the same direction in different planes are matched with probability $1/(q(q+1))$, because their
direction is chosen with probability $1/(q+1)$.
\end{enumerate}
Two vertices of $G$ in different planes are called a \emph{cross pair}. Two disjoint pairs $\{u,u'\}$ and $\{w,w'\}$ of vertices are
\emph{joined} if $uw$, $uw'$, $u'w$ and $u'w'$ are edges of $G$. Let
\[
  \lambda=\ln(q^2N),\qquad s=\lceil2q(q+1)\lambda\rceil,\qquad t=\lceil4q^4\lambda\rceil .
\]

\begin{lemma}\label{lem:random}
With positive probability $G$ has the following two properties.
\begin{enumerate}
\item[(A)] If one line is chosen in each of $s+1$ different planes, and all these lines have the same direction, then two of them are
matched.
\item[(B)] Among any $t+1$ cross pairs such that no plane meets two of them there are two that are joined.
\end{enumerate}
\end{lemma}

\begin{proof}
There are at most $(q+1)(qN)^{s+1}$ ways to choose the lines in (A). For each of them the $s(s+1)/2$ events that two of the lines are
matched belong to different pairs of planes, so they are independent. By (b) the probability that (A) is false is at most
\[
  (q+1)\,(qN)^{s+1}\Bigl(1-\frac1{q(q+1)}\Bigr)^{s(s+1)/2}\le(q+1)\,(qN)^{s+1}\exp\Bigl(-\frac{s(s+1)}{2q(q+1)}\Bigr)
  \le(q+1)\,(qN)^{s+1}(q^2N)^{-(s+1)}=\frac{q+1}{q^{s+1}},
\]
and this is less than $1/2$, since $s\ge3$.

Let $\{u,u'\}$ and $\{w,w'\}$ be cross pairs such that no plane meets both. The four edges between them belong to four different pairs
of planes, so they are present independently, and by (a) the two pairs are joined with probability $q^{-4}$. For $t+1$ cross pairs as in
(B) the $t(t+1)/2$ events that two of them are joined belong to disjoint sets of pairs of planes, so they are independent as well. There
are at most $\frac12(q^2N)^2$ cross pairs. So the probability that (B) is false is at most
\[
  \Bigl(\frac{(q^2N)^2}2\Bigr)^{t+1}\bigl(1-q^{-4}\bigr)^{t(t+1)/2}\le\frac{(q^2N)^{2(t+1)}}{2^{t+1}}\exp\Bigl(-\frac{t(t+1)}{2q^4}\Bigr)
  \le2^{-(t+1)}<\frac12 .
\]
Hence (A) and (B) are true at the same time with positive probability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take a graph $G$ with the properties (A) and (B). By Lemma~\ref{lem:upper} we only have to consider an acyclic coloring $f$ of $G$ and
to find many colors. Choose as many pairwise disjoint pairs of vertices as possible such that the two vertices of each pair have the
same color. All vertices that are not in these pairs have different colors. So if $z_1$ of the pairs are inside a plane and $z_2$ of
them are cross pairs, then $f$ has at least $q^2N-2z_1-2z_2$ colors. No two of the pairs $\{u,u'\}$ and $\{w,w'\}$ are joined, because
otherwise $u,w,u',w'$ is a cycle with two colors.

Consider a direction $d$ and all planes that contain one of the pairs on a line with the direction $d$. If there were $s+1$ such planes,
then by (A) two of these lines in different planes would be matched, and the pairs on them would be joined. So there are at most $s$ such
planes for each of the $q+1$ directions. Every pair inside a plane is on a line, and a plane contains at most $q^2/2$ disjoint pairs.
Hence $z_1\le(q+1)s\,q^2/2$.

A cross pair meets two planes, and at most $2q^2-1$ of our pairs, including this one, meet one of these two planes. So if
$z_2>(2q^2-1)t$, then we could choose $t+1$ of the cross pairs one after the other such that no plane meets two of them. By (B) two of
them would be joined, a contradiction. Hence $z_2\le(2q^2-1)t$.

Altogether we get
\begin{align*}
  2z_1+2z_2&\le q^2(q+1)\bigl(2q(q+1)\lambda+1\bigr)+2(2q^2-1)\bigl(4q^4\lambda+1\bigr)\\
  &=16q^6\lambda+2q^3(q-1)^2\lambda+q^3+5q^2-2\ \le\ 17q^6\lambda .
\end{align*}
Here we used that $(q-1)^2/q^3\le4/27$ for all $q\ge2$, so that $2q^3(q-1)^2\lambda<\frac13q^6\lambda$, and that
$q^3+5q^2<\frac23q^6\lambda$, because $\lambda\ge\ln8>2$. So $f$ has at least $q^2N-17q^6\ln(q^2N)$ colors.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:power}]
Let $q\ge3$ be a prime number and $N=\lceil400q^4\ln q\rceil$. Then $N\le401q^4\ln q$ and $\ln(q^2N)\le6\ln q+\ln\ln q+6$. Since
$34\,(6\ln q+\ln\ln q+6)<400\ln q$ for all $q\ge3$, we have $17q^6\ln(q^2N)\le q^2N/2$. So the graph $G$ of Theorem~\ref{thm:main}
satisfies $\ca(G)\ge q^2N/2$. Let $n=\ca(G\times K_2)$ or $n=\cs(G\times K_2)$. In both cases $n\le2qN\le801q^5\ln q$, and
\[
  \cs(G)\ge\ca(G)\ge\frac{q^2N}2=\frac q4\cdot2qN\ge\frac{qn}4 .
\]
By \eqref{eq:square} we have $2n^2\ge\ca(G)\ge q^2N/2\ge200q^6\ln q$. So $n\ge q$, and $n$ tends to infinity with $q$. From
$n\le801q^5\ln n$ we get $q\ge(n/(801\ln n))^{1/5}$. Now $4\cdot801^{1/5}<16$ gives the claim.
\end{proof}

\section{Star colorings}\label{sec:star}

\begin{proposition}\label{prop:star}
$\cs(G)\le2n^2-n$ for $n=\cs(G\times K_2)$ and every graph $G$.
\end{proposition}

\begin{proof}
We follow the proof of \cite[Theorem 2.7]{ST}. Let $f$ be a star coloring of $G\times K_2$ with the colors $1,\dots,n$, and let $F_{ij}$
be the set of all vertices $v$ of $G$ with $f(v,1)=i$ and $f(v,2)=j$. The sets $F_{ii}$ are independent in $G$. Let $i\ne j$. Suppose
that $F_{ij}$ contains a path $v_1,v_2,v_3,v_4$ of $G$ or a triangle $v_1,v_2,v_3$, and let $v_4=v_1$ in the second case. Then
$(v_1,1),(v_2,2),(v_3,1),(v_4,2)$ is a path in $G\times K_2$ with the colors $i,j,i,j$, a contradiction. So $F_{ij}$ induces a graph
without triangles and without paths with four vertices, and the components of such a graph are stars. In the same way there is no path
$v_1,v_2,v_3,v_4$ in $G$ that alternates between two
different sets $F_{ij}$ and $F_{kl}$, since it would give a path with the colors $i,l,i,l$. Now color each set $F_{ii}$ with one color
and each set $F_{ij}$ with $i\ne j$ with two colors, one for the centers and one for the leaves of the stars, with different colors
for different sets. This is a star coloring of $G$ with at most $n+2n(n-1)=2n^2-n$ colors.
\end{proof}

\section{Computations and questions}

The proofs do not depend on a computer. Two programs in the ancillary files test the statements from the definitions. They compute
the numbers for all connected graphs with at most six vertices, check the coloring of Lemma~\ref{lem:upper} for random choices with
$q\le7$, count the probabilities in (a) and (b) for $q\le5$, and test the inequalities with explicit constants for all prime numbers $q$
below $2000$. For the M\"obius ladder $G$ with eight vertices, which is a cycle of length eight with its four longest diagonals, they
find $\cs(G)=6$ and $\cs(G\times K_2)=4$, and $\ca(G)=4$ and $\ca(G\times K_2)=3$.

\begin{enumerate}
\item Let $\alpha$ be the infimum of all numbers $e$ such that $\ca(G)\le C\,\ca(G\times K_2)^e$ for some constant $C$ and all graphs $G$.
By \eqref{eq:square} and Corollary~\ref{cor:power} we have $6/5\le\alpha\le2$. What is the value of $\alpha$?
\item Is $\ca(G\times H)\ge\min\{\ca(G),\ca(H)\}$ for all graphs $G$ and $H$? This is \cite[Question 2.10]{ST}. Our graphs do not answer
it.
\end{enumerate}

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}